\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
]{article}
\usepackage{xcolor}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\else % if luatex or xetex
  \usepackage{unicode-math} % this also loads fontspec
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} % for calculating minipage widths
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={Unbounded Distance Degradation in Fixed-Degree Covers of Bivariate Bicycle Quantum Codes},
  pdfauthor={Aleksandr Gaifi},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Unbounded Distance Degradation in Fixed-Degree Covers of
Bivariate Bicycle Quantum Codes}
\author{Aleksandr Gaifi}
\date{16 December 2026}

\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{221E}{\ensuremath{\infty}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\leq}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\geq}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\neq}}
\DeclareUnicodeCharacter{2261}{\ensuremath{\equiv}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\DeclareUnicodeCharacter{03A6}{\ensuremath{\Phi}}
\DeclareUnicodeCharacter{00B2}{\ensuremath{^2}}
\DeclareUnicodeCharacter{00B3}{\ensuremath{^3}}
\DeclareUnicodeCharacter{00B1}{\ensuremath{\pm}}
\DeclareUnicodeCharacter{00D7}{\ensuremath{\times}}
\DeclareUnicodeCharacter{00B7}{\ensuremath{\cdot}}
\DeclareUnicodeCharacter{03BC}{\ensuremath{\mu}}
\DeclareUnicodeCharacter{03C1}{\ensuremath{\rho}}
\DeclareUnicodeCharacter{03A3}{\ensuremath{\Sigma}}
\DeclareUnicodeCharacter{2248}{\ensuremath{\approx}}
\DeclareUnicodeCharacter{221A}{\ensuremath{\sqrt{\vphantom{x}}}}
\DeclareUnicodeCharacter{2032}{\ensuremath{\prime}}
\DeclareUnicodeCharacter{2245}{\ensuremath{\cong}}
\DeclareUnicodeCharacter{230A}{\ensuremath{\lfloor}}
\DeclareUnicodeCharacter{230B}{\ensuremath{\rfloor}}
\DeclareUnicodeCharacter{2194}{\ensuremath{\leftrightarrow}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2217}{\ensuremath{\ast}}
\DeclareUnicodeCharacter{2218}{\ensuremath{\circ}}
\DeclareUnicodeCharacter{22EF}{\ensuremath{\cdots}}
\DeclareUnicodeCharacter{2080}{\ensuremath{_0}}
\DeclareUnicodeCharacter{2081}{\ensuremath{_1}}
\DeclareUnicodeCharacter{2082}{\ensuremath{_2}}
\DeclareUnicodeCharacter{2083}{\ensuremath{_3}}
\DeclareUnicodeCharacter{2074}{\ensuremath{^4}}
\DeclareUnicodeCharacter{207B}{\ensuremath{^-}}
\DeclareUnicodeCharacter{220E}{\ensuremath{\square}}
\DeclareUnicodeCharacter{21A6}{\ensuremath{\mapsto}}
\begin{document}
\maketitle

\textbf{Research preprint \textbar{} consolidated revision 0.3
\textbar{} 16 December 2026}

Aleksandr Gaifi · ORCID 0009-0005-1975-9900

\subsection{Abstract}\label{abstract}

We study the behavior of minimum distance under connected
term-preserving covers of bivariate bicycle CSS codes. For uniform
ternary trinomial checks, we construct an infinite family indexed by
\(m=7^j\), \(j\geq3\), with base parameters \([[6m,2,d]]_3\),
\(d\geq\lfloor a/2\rfloor+1\), and three-sheeted covering parameters
\([[18m,4,6]]_3\), where \(a\sim\sqrt m\). Thus the covering-to-base
distance ratio tends to zero at fixed covering degree. In a separate
generalized 2+4-term family over \(\mathbb F_p\), the base distance lies
between \(s\) and \(2s+1\) while the cover distance is at most \(p\);
exact base distances are established for selected characteristics and
parameters. A low-weight exclusion lemma for uniform ternary trinomials
supplies further context. The arguments target the lower distance
inequality of Conjecture 2 of Symons, Rajput and Browne
(arXiv:2511.13560v3). Two independent finite implementations replay
ranks, connectivity, and explicit logical witnesses across fourteen
parameter cases. They do not independently prove the infinite distance
bounds.

\subsection{Reading guide}\label{reading-guide}

The main theorem concerns strict 3+3 ternary checks. Appendix A proves
the broader 2+4 family for any prime. Appendix B refines its distance
estimates; Appendix C gives a separate low-weight exclusion for the
strict ternary class. These are distinct, complementary statements, not
repeated claims of priority. The finite verification package is
described in Appendix D.

\subsection{Theorem}\label{theorem}

For every integer j≥3, let m=7\^{}j. Choose a=floor(sqrt(m−1)),
decreasing it by one if a≡1 (mod 3). In particular a≥18, a²\textless m,
and a≠1 (mod 3). Over F\_3 define

\[
A=1+y^a+xy^{-1},\qquad B=1+xy+y^{a+1}.
\]

Use these same Laurent polynomials on the base group G=C\_3×C\_m and the
covering group G'=C\_3×C\_(3m). The projection is reduction of the y
exponent modulo m. Both defining polynomials have exactly three distinct
monomials, all with coefficient 1; both weighted Tanner graphs are
connected; the graph cover has degree 3. The resulting CSS codes have
parameters

\[
[[6m,2,d]]_3\longrightarrow[[18m,4,6]]_3,\qquad d\geq\lfloor a/2\rfloor+1.
\]

Consequently d tends to infinity and d\_cover/d tends to zero for a
fixed-degree, connected, strict 3+3 term-preserving cover. In fact the
relative distance ratio is O(m\^{}(−1/2)). Every j≥3 violates the
proposed lower distance inequality. If a≡1 mod 3 is retained instead,
the same argument gives cover dimension 6 rather than 4 (provided
a²\textless m and a≥12).

The statement concerns code distance, not circuit-level error rate or a
positive asymptotic encoding rate. It does not extend the conclusion to
binary codes, all ternary codes, or covers with fixed logical dimension.

\subsection{1. CSS convention and connected weighted
cover}\label{css-convention-and-connected-weighted-cover}

Let R be the commutative group algebra. Use X-stabilizers (Ar,Br) and
Z-stabilizers (B* r,−A* r), where * is inversion of all group elements.
Commutation follows from AB=BA. An X cycle is (u,v) with Bu−Av=0; its
stabilizer class is modulo (Ar,Br). The signed swap and inversion
(u,v)→(v\emph{,−u}) identify the X and Z logical sectors, preserving
weight.

Projection G'→G preserves the three distinct terms of each polynomial,
their coefficients, and the local incident edges of all check and data
vertices. Thus it is a weighted three-sheeted Tanner graph cover. Since
both A and B contain 1, their support differences generate the subgroup
generated by y\^{}a, xy\^{}(−1), xy and y\^{}(a+1). The difference of
the first and last gives y; combining y and xy gives x. Hence they
generate the entire group in both cases. To see Tanner connectivity
explicitly, X-check vertices at positions differing by any difference of
A (or B) supports can be joined via a data vertex in the corresponding
block. Every data vertex and every Z-check is incident to this connected
component. This proves connectivity.

\subsection{2. Logical dimensions}\label{logical-dimensions}

Write e=x−1, so e³=0 in characteristic 3. Write
F(y)=1+y\textsuperscript{a+y}(−1). Then

\[
A=F(y)+ey^{-1},\qquad B=yA+e(y-1).
\]

First, F(α)≠0 for every m-th root of unity α≠1 in an algebraic closure
of F\_3. Indeed, α has order r=7\^{}h for some 1≤h≤j. The order of 3
modulo 7 is 6, and 3\^{}6−1=728 has 7-adic valuation exactly 1. By the
binomial expansion (or the usual prime-power order lifting),
ord\_(7\textsuperscript{h)(3)=6·7}(h−1). Hence the cyclotomic polynomial
Φ\_r is irreducible over F\_3, with

\[
\Phi_r(y)=1+y^{r/7}+\cdots+y^{6r/7}.
\]

Reduce the three exponents of F modulo r to obtain a polynomial P of
degree \textless r. It is nonzero: the exponents 0 and −1 are distinct
modulo r, and at most two of the three terms can coincide, with nonzero
coefficient 2. If P vanished at α, Φ\_r would divide P. Any nonzero such
multiple of degree \textless r is Φ\_r Q with deg Q\textless r/7; the
seven translated copies of Q have disjoint supports, so it has at least
seven nonzero coefficients. But P has at most three, a contradiction.

Since 3 does not divide m, y\^{}m−1 is squarefree. The base ring
decomposes by the irreducible factors of y\^{}m−1, with x represented by
e and e³=0. At every factor except y−1, A is a unit: its reduction
modulo e is the nonzero field element F. At y=1, A=B=e. Therefore the
base quotient R/(A,B) has dimension 1 over F\_3.

For the cover, y\textsuperscript{(3m)−1=(y}m−1)\^{}3. At the factors
other than y−1, A remains a unit, since its residue in the corresponding
field is nonzero. The remaining factor is

\[
S=\mathbb F_3[e,z]/(e^3,z^3),\qquad z=y-1.
\]

A=0 solves uniquely for e because y is a unit:

\[
e=-(1+y+y^{a+1})=-(a+2)z+O(z^2).
\]

Substitution is legitimate in S: this expression has zero constant term
and cube zero, so the relation e³=0 is redundant after eliminating e. By
B−yA=ez, the quotient S/(A,B) is F\_3{[}z{]}/(z³,−(a+2)z²). If a≠1 mod
3, its dimension is 2; if a≡1 mod 3, its dimension is 3.

For completeness, the number of logical qutrits of this CSS complex is 2
dim R/(A,B). The annihilator of the ideal (A,B) is the kernel of
r→(Ar,Br). The coefficient-of-identity pairing on a finite group algebra
is nondegenerate; this annihilator is the orthogonal complement of the
ideal. Its dimension therefore equals dim R/(A,B). X and Z row ranks are
equal by signed swap and inversion, so k=2 dim R−2 rank(H\_X)=2 dim
R/(A,B). This establishes k=2 and k'=4 (or 6 in the exceptional case).

\subsection{3. A nontrivial weight-six logical in every
cover}\label{a-nontrivial-weight-six-logical-in-every-cover}

Let N=1+x+x²=e². Then g=(N,yN) has weight six and is an X cycle because

\[
BN-AyN=e(y-1)N=0.
\]

Suppose g=(Ar,Br). Project this relation to the factor S above.
Subtracting y times the first equation from the second gives ezr=0. In
S, the annihilator of ez is the ideal (e²,z²): on the basis e\^{}i
z\^{}l, 0≤i,l≤2, multiplication by ez kills exactly the monomials with
i=2 or l=2, and is injective on the span of the other four. Hence r(e,0)
is a multiple of e². Evaluating Ar=e² at z=0 gives e r(e,0)=e², but the
left side is zero. Contradiction. The cycle is nontrivial, and d'≤6.

\subsection{4. Universal Laurent
complex}\label{universal-laurent-complex}

Introduce two independent Laurent variables Y,T, and let

\[
\begin{aligned}L&=\mathbb F_3[e]/(e^3)[Y^{\pm1},T^{\pm1}],\quad x=1+e,\\A_\infty&=1+T+xY^{-1},\qquad B_\infty=1+xY+YT,\\B_\infty-YA_\infty&=e(Y-1).\end{aligned}
\]

The homomorphism to either finite code is Y→y, T→y\^{}a, with x
unchanged. A∞ is a nonzero divisor: after multiplying any nonzero
Laurent polynomial by a power of T, its product with the monic
degree-one polynomial A∞ has a nonzero leading coefficient in T. This
argument works even though e is nilpotent.

The quotient by A∞ is the localization of F\_3{[}e{]}/(e³){[}Y\^{}±1{]}
obtained by inverting 1+xY\^{}(−1), since T must be invertible. In that
ring Y−1 is a nonzero divisor (multiplication by a monic polynomial is
injective, and localization preserves injectivity). The annihilator of e
is the ideal (e²), also after localization, by exactness of
localization. Thus the annihilator of e(Y−1) in L/(A∞) is (e²).

Any finite-support X cycle (u,v) in L obeys A∞(v−Yu)=e(Y−1)u. Modulo A∞
this implies u≡e²t. Choose Laurent lifts r,t with u=A∞r+e²t. Using the
nonzero-divisor property of A∞ gives

\[
(u,v)=(A_\infty r,B_\infty r)+e^2(t,Yt).\tag{1}
\]

Every such universal cycle maps to a base stabilizer. In the base
factors other than y−1, A is a unit, so every cycle is a stabilizer. In
the remaining factor Y=T=1, A=B=e, and the second term in (1) becomes
(e²t,e²t)=(e,e)·et, also a stabilizer. The Chinese remainder
decomposition combines these stabilizer preimages into one element of
the base ring.

\subsection{5. Lifting sufficiently short finite
cycles}\label{lifting-sufficiently-short-finite-cycles}

For a finite cycle of weight w, consider the bipartite subgraph
consisting of its nonzero data coordinates and all adjacent opposing
checks, with their edges. In the polynomial equation Bu−Av=0, a left
data term contributes to checks with offsets from B and a right data
term with offsets from A. Each connected component is itself a cycle,
since the check sums within it are zero and no check is shared by
distinct components.

Label each incidence edge by its two integer Laurent displacements in
(Y,T), in the direction data→check, and reverse its sign in the opposite
direction. For A these offsets are (0,0),(0,1),(−1,0); for B they are
(0,0),(1,0),(1,1). The x displacement is kept separately in C\_3. Within
either data block, the difference between any two offsets has l1 norm at
most 2.

For any simple closed walk (simple cycle) in a component, every
intermediate data vertex contributes a difference between two offsets of
its own block. A simple cycle visits at most w data vertices, so its
total (i,l) displacement has \textbar i\textbar+\textbar l\textbar≤2w.
In the finite group, closure implies i+a l=0 modulo the y period M,
which is m for the base and 3m for the cover.

If 2w≤a and a²\textless m, then \textbar i+a
l\textbar≤a(\textbar i\textbar+\textbar l\textbar)≤a²\textless m≤M. Thus
i+a l=0 as an integer. A nonzero integer solution would have
\textbar i\textbar+\textbar l\textbar=(a+1)\textbar l\textbar≥a+1,
impossible. All simple cycle displacements vanish. Equivalently all
closed walk displacements vanish, since a closed walk decomposes into
simple cycles and immediate backtracks.

Assign an arbitrary lift in Z² to one vertex of each connected
component, then propagate lifts along incidence edges. The vanishing
just proved ensures path independence. Keep the original x coordinate in
C\_3. Distinct vertices of the same type cannot collide in the lift
because their projections were distinct. Each occupied data vertex has
all its original incident edges, and every lifted check has exactly the
incident nonzero terms of its finite counterpart. Consequently the
lifted coefficients satisfy the same zero check sums. The lifted
component is a finite-support Laurent cycle with the original weight;
its projection is the original component.

For the base, Section 4 implies every such component is a stabilizer.
Their sum is a stabilizer. Hence no nontrivial base logical can have
2w≤a, proving d≥floor(a/2)+1. The signed swap and inversion give the
same conclusion for the other sector.

\subsection{6. Universal minimum cycle weight and exact cover
distance}\label{universal-minimum-cycle-weight-and-exact-cover-distance}

In fact every nonzero finite-support cycle of L has weight at least six.
Use (1) and expand r=r0+e r1+e²r2 with ri in
D=F\_3{[}Y\textsuperscript{±1,T}±1{]}. Put F∞=1+T+Y\^{}(−1). If r0≠0,
the reductions of the two components modulo e are F∞r0 and YF∞r0. The
Newton polygon of a product of nonzero Laurent polynomials over a field
is the Minkowski sum of their Newton polygons: for each exposing
direction, the product of the corresponding initial forms is nonzero in
the Laurent domain. Since F∞ has a nondegenerate triangular Newton
polygon, F∞r0 has at least three nonzero monomials. Reduction modulo e
sums the three x coefficients within each (Y,T) fiber, so each nonzero
projected monomial needs at least one nonzero physical coordinate. Both
components together have weight at least six.

If r0=0 but r1≠0, the first nonzero e-adic coefficient of the components
is F∞r1 and YF∞r1 at e degree 1. Both have at least three nonzero
monomials by the same argument. Each corresponding fiber needs at least
one nonzero physical coordinate (indeed at least two, because its
augmentation is zero), again giving weight at least six.

If r0=r1=0, both components are multiples of e² and v=Yu by (1). Every
nonzero e² fiber is a scalar multiple of (1,1,1) in the x basis, hence
has weight three. As Y is a unit, a nonzero cycle has at least one such
fiber in each block, giving total weight at least six.

Now a≥18, so every finite cover cycle of weight at most five would
satisfy 2w≤a and lift by Section 5 to a nonzero universal cycle of
weight at most five, a contradiction. No such cycle exists. Together
with Section 3 and sector symmetry, this proves d'=6 exactly.

\subsection{7. Consequence and checks}\label{consequence-and-checks}

For m=7\^{}j and the specified a, a\textasciitilde sqrt(m). Thus d' / d
≤ 6/(floor(a/2)+1)→0, even with strict uniform trinomials, fixed cover
degree 3, k=2 and k'=4. This strengthens the restriction on check
supports relative to the separate 2+4-term family in Appendix A. It
disproves the proposed monotone lower distance inequality for this class
if the argument passes independent scientific review. It does not assert
a new universal upper bound on distance, an optimal construction, or an
engineering improvement in physical quantum memory.

The separately implemented Python checker verify\_independent.py
accompanies this source package. It checks finite ranks, connectedness,
term projection, a weight-six logical witness and rejection of a
corrupted witness. It does not calculate exact distance or independently
certify the analytic theorem. The earlier computational claims in the
original dated proof are preserved in the Zenodo source; the original
exhaustive-search scripts have not been recovered. Run the checker with
Python 3 (standard library only).

\subsection{Appendix A. Generalized 2+4 construction over arbitrary
prime
fields}\label{appendix-a.-generalized-24-construction-over-arbitrary-prime-fields}

\subsubsection{Statement}\label{statement}

Let p be any prime and s ≥ 2 an integer. Write q=s² and m=pq. Work over
F\_p.~On the base group Z\_m, equivalently Z\_1 × Z\_m, define

\begin{verbatim}
A = 1 − y,
B = (1 − y^q)(1 − y^s).
\end{verbatim}

On the cover group Z\_p × Z\_m, define

\begin{verbatim}
A' = 1 − y,
B' = (1 − y^q)(1 − x y^s).
\end{verbatim}

Use the group-algebra CSS convention with X rows (Ar,Br) and Z rows (B*
r,−A* r), where * sends each group element to its inverse. Both Tanner
graphs are connected, and forgetting x gives a term- and
coefficient-preserving p-sheeted cover. Both have check weight six. The
parameters satisfy

\begin{verbatim}
base:  n = 2 p s²,  k = 2,     s ≤ d ≤ 2s+1;
cover: n' = 2 p² s², k' = 2p,  d' ≤ p.
\end{verbatim}

For p=3, d'=3 exactly (also d'=2 when p=2). Hence at fixed p, d'/d ≤ p/s
→ 0. In particular s\textgreater p gives a strict violation of the
proposed lower distance bound. There is no positive size-independent
lower ratio in this generalized (2+4)-term class. No claim is made for
the strict three-plus-three subclass, for bounded-range geometric
locality, for constant encoding rate, or for covers with unchanged k.

\subsubsection{Proof}\label{proof}

\paragraph{1. CSS condition, graph covering, connectedness, dimension
and sector
symmetry}\label{css-condition-graph-covering-connectedness-dimension-and-sector-symmetry}

The group algebra is commutative. The matrices H\_X={[}M\_A M\_B{]} and
H\_Z={[}M\_B\^{}T −M\_A\^{}T{]} commute in the CSS sense: H\_X
H\_Z\^{}T=0. Here M\_A and M\_B are the circulants implementing the
displayed X rows. The cover follows from projection x→1: the two
monomials of A' and four monomials of B' project bijectively to the
distinct corresponding terms of A and B with the same coefficients. On
each qudit or check vertex, every incident edge projects bijectively,
including its nonzero coefficient. Each vertex has p preimages. The
Tanner graph is connected: support differences in A generate the
y-direction, and the difference (1,s) from B' together with (0,1)
generates both directions of the cover group. In more detail, pairs of
left data vertices connected to a common X-check allow translations by
differences in A, and pairs of Z-check vertices sharing an appropriate
left data vertex allow differences in B; equivalently a path from an
X-check to another via a right data vertex gives the differences in B.
Thus all X-check positions are connected, and every data vertex and
Z-check is incident to that component. The analogous base graph uses
only y. The four B terms are distinct since s\textless q and
q+s\textless m. The same holds after lifting.

In both algebras B is divisible by A, and B' by A'. Consequently the
kernel of r↦(Ar,Br) equals the kernel of multiplication by 1−y. The
latter consists of vectors constant along the y-direction, one scalar on
the base and p scalars on the cover. Thus X ranks are m−1 and pm−p.~Z
ranks are the same by inversion and swapping blocks (with a sign), so
k=2 and k'=2p.

An X-type logical is represented by (u,v) with B u−A v=0, modulo
(Ar,Br). Inversion and the signed swap (u,v)↦(v\emph{,−u}) map the X
sector to the Z sector, preserving support size and stabilizer
membership. Hence their distances are equal. It suffices to analyze the
X sector.

\paragraph{2. Base lower bound}\label{base-lower-bound}

Let S\_s=1+y+⋯+y\^{}\{s−1\}, N=1+y+⋯+y\^{}\{m−1\}, and T=(1−y\^{}q)S\_s.
Since B=A T, any X cycle has

\begin{verbatim}
v=T u+cN,  c∈F_p.
\end{verbatim}

Indeed the kernel of A is F\_p N. A cycle of this form is a stabilizer
if and only if c=0 and u(1)=0. The forward direction follows from
(u,v)=(Ar,Br); conversely the augmentation-zero subspace is the image of
1−y, so u=Ar implies Tu=Br.

Suppose a nontrivial logical had total weight L=wt(u)+wt(v)\textless s.

If c≠0, T has weight 2s, so wt(Tu)≤2s wt(u). Adding cN gives

\begin{verbatim}
wt(v) ≥ m−2s wt(u) ≥ p s²−2s(s−1) ≥ 2s,
\end{verbatim}

contrary to L\textless s. Thus c=0 and u(1)≠0.

Project u to U in F\_p{[}Z\_q{]} by reducing exponents modulo q, and
write F=S\_s U. Then wt(U)≤wt(u). To bound wt(F), let z=S\_s u in
F\_p{[}Z\_m{]}. Since v=(1−y\^{}q)z, write the coordinates in each
residue class i modulo q as z\_\{i,j\}, v\_\{i,j\} for j∈Z\_p.~The
relation v\_\{i,j\}=z\_\{i,j\}−z\_\{i,j−1\} implies

\begin{verbatim}
Σ_{j=0}^{p−1} j v_{i,j} = −Σ_{j=0}^{p−1} z_{i,j} = −F_i  (in F_p).
\end{verbatim}

The equality uses j modulo p and holds also at the cyclic boundary.
Every nonzero F\_i therefore requires at least one nonzero coordinate of
v. Consequently wt(F)≤wt(v).

Now (1−y)F=(1−y\^{}s)U in F\_p{[}Z\_q{]}. Regard F and −U as
coefficients of oriented edges i→i+1 and i→i+s on the cyclic vertex set
Z\_q. They define a graph 1-cycle (zero boundary). Its support has at
most wt(F)+wt(U)≤L\textless s edges. Over any field, the cycle space of
this support graph is spanned by oriented fundamental cycles of a
spanning forest. Each such cycle has length at most the total number of
support edges, hence \textless s.

For a fundamental cycle, let t be the signed number of length-s edges
and l the signed number of length-one edges, counted as integers.
Closure gives s t+l=0 mod q. Since its length is \textless s, \textbar s
t+l\textbar\textless s²=q, hence s t+l=0 as an integer. If t≠0, then
\textbar l\textbar≥s, which is impossible for a cycle of length
\textless s. Thus t=0. The sum of coefficients on the long edges of
every such cycle is zero, also in F\_p.~Linear combination gives U(1)=0.
But U(1)=u(1)≠0, a contradiction. This proves d≥s in both sectors.

For the upper bound, take u=1 and v=T. This is a nontrivial logical
since u(1)=1, and T has 2s nonzero terms. Thus d≤2s+1.

\paragraph{3. The cover has a constant-weight
logical}\label{the-cover-has-a-constant-weight-logical}

Let w=1+y\textsuperscript{q+⋯+y}\{(p−1)q\}, supported in the x=0 sheet.
Then (1−y\^{}q)w=0. The vector (w,0) is a cycle because B'w=0; its
weight is p.

Assume it were a stabilizer, so for some r,

\begin{verbatim}
(1−y)r=w,  (1−y^q)(1−xy^s)r=0.
\end{verbatim}

Put C=(1−y\^{}q)r. The first equation gives (1−y)C=0, so C is constant
along y in each x-sheet. The second equation becomes (1−x)C=0, so those
constants are equal for all x. On every x≠0 sheet, the first equation
says (1−y)r\_x=0, and therefore C\_x=0. Hence C=0. In particular r\_0 is
q-periodic. But the equation (1−y)r\_0=w now reduces on one period to a
cyclic first-difference equation with right-hand side consisting of a
single 1 at residue zero. The sum of the left-hand side over a period is
zero, while the right-hand side sums to 1. Contradiction. Thus (w,0) is
a genuine logical, and d'≤p.

For p=3, no weight-one logical exists because every column of both check
matrices is nonzero. No weight-two cycle exists because no two columns
of either matrix are proportional. Within a two-term block a nonzero
translation cannot preserve a pair at separation one on Z\_m
(m\textgreater2); within the four-term block a translation preserving
its support must preserve the two occupied x-sheets (on Z\_3, a
two-element subset has trivial translation stabilizer), and then
preserve a pair at separation q on Z\_\{3q\}, also impossible for a
nonzero translation since q has order 3. Columns of different blocks
have distinct weights two and four. Inversion preserves these facts for
the other check matrix. Hence d'≥3, and d'=3. For p=2, the
nonzero-column argument already implies d'≥2, so d'=2.

\paragraph{4. Consequence}\label{consequence}

For fixed p, let s grow. The cover degree stays p and both check weights
remain six, while d grows at least linearly in s and d'≤p.~Thus d'/d→0.
The p=3 construction directly violates the lower inequality of
Conjecture 2 in Symons, Rajput and Browne (arXiv:2511.13560v3, §4.4), in
the generalized BB class used for qudit codes. The strict trinomial
family is established separately in the main theorem.

\subsection{Appendix B. Exact-distance refinements for the generalized
family}\label{appendix-b.-exact-distance-refinements-for-the-generalized-family}

\subsubsection{Theorem}\label{theorem-1}

Let p be prime, s\textgreater=2, q=s², m=pq. Over F\_p{[}Z\_m{]}, take
A=1-y, B=(1-y\textsuperscript{q)(1-y}s). Its connected p-cover over Z\_p
× Z\_m uses A'=A, B'=(1-y\textsuperscript{q)(1-xy}s).

\begin{itemize}
\tightlist
\item
  p=2: d=s and d'=2, for every s.
\item
  p=3, 3\textbar s: d=2s and d'=3. Equivalently {[}{[}54t²,2,6t{]}{]} →
  {[}{[}162t²,6,3{]}{]} for s=3t, and d'/d=1/(2t).
\item
  p\textgreater=5, p\textbar s: d=2s+1 and d'\textless=p.
\end{itemize}

\subsubsection{Proof}\label{proof-1}

In the base X sector, write S\_s=1+y+\ldots+y\^{}(s-1),
N=1+y+\ldots+y\^{}(m-1), T=(1-y\^{}q)S\_s. The original proof
establishes v=Tu+cN for every cycle (u,v), with a nontrivial class iff
c!=0 or u(1)!=0. The signed swap and inversion identify the two sector
distances. It also proves d\textgreater=s, d\textless=2s+1, and d'=p for
p=2,3 (d'\textless=p otherwise).

\textbf{Case c!=0.} Put z=S\_s u. In each fiber i modulo q,
v\_(i,j)=z\_(i,j)-z\_(i,j-1)+c for j∈Z\_p.~The fiber sum of v is zero.
If this fiber is nonzero, it has weight at least two. Otherwise the
difference equation with nonzero c implies that the entries of z run
through all p field elements, so exactly p-1 are nonzero. Thus, with
t\_i and l\_i the two fiber weights, 1\textless=t\_i/(p-1)+l\_i/2.
Summing gives q\textless=s wt(u)/(p-1)+wt(v)/2. Therefore
wt(u)+wt(v)\textgreater=min((p-1)s,2q).

The explicit logical u=(sum\_\{j=1\}\^{}\{p-1\} j
y\textsuperscript{(jq))(sum\_\{i=0\}}\{s-1\} y\^{}(is)), v=0 has weight
(p-1)s. Indeed z is constant j on block j of q consecutive coordinates,
(1-y\^{}q)z=N (including the cyclic wrap), and c=-1. It is nontrivial
because c!=0. For p=2 this upper bound and the original lower bound give
d=s.

\textbf{Case c=0 and p\textbar s.} Project u modulo q to U and let
F=S\_s U. The original fiber moment identity sum\_j j v\_(i,j)=-F\_i and
the zero fiber sum imply wt(v)\textgreater=2wt(F), since every nonzero
F\_i requires at least two nonzero entries in that fiber. Consequently
wt(U)+2wt(F)\textless=wt(u)+wt(v).

On Z\_q, place coefficients F on directed length-one edges of weight two
and -U on directed length-s edges of weight one. They form a graph
1-cycle because (1-y)F=(1-y\^{}s)U. Its support graph has total weighted
size at most the logical weight. The cycle space of the support graph is
spanned by signed fundamental cycles of a spanning forest, each with
weighted length no greater than the support's total weighted size.

Suppose the logical has weight \textless=2s. Every such fundamental
cycle has signed integer counts t of length-s edges and l of length-one
edges with st+l=0 mod s² and weighted length \textless=2s. Thus l is a
multiple of s. If \textbar l\textbar\textgreater=s, short edges consume
the entire budget, so t=0. If \textbar l\textbar\textless s, l=0 and t
is a multiple of s. In both cases t=0 in F\_p because p\textbar s. The
sum of long-edge coefficients is zero for every fundamental cycle and
hence for the given cycle. This means U(1)=u(1)=0, contrary to
nontriviality. So c=0 logicals have weight \textgreater=2s+1. The cycle
u=1,v=T attains it.

For p=3 and 3\textbar s, the c!=0 lower bound is 2s and its explicit
witness attains it, while c=0 requires \textgreater=2s+1. For
p\textgreater=5 and p\textbar s, min((p-1)s,2s²)\textgreater2s+1, and
the c=0 witness is optimal. Cover bounds and ranks are unchanged. QED.

\subsection{Appendix C. Low-weight exclusion for uniform ternary
trinomials}\label{appendix-c.-low-weight-exclusion-for-uniform-ternary-trinomials}

\subsubsection{Proposition}\label{proposition}

Let A,B each be a sum of three distinct group elements with coefficient
1 over F\_3 in a finite abelian group G. Use H\_X={[}M\_A M\_B{]},
H\_Z={[}M\_B\^{}T -M\_A\^{}T{]}. Assume k\textgreater0. Then d≠1,3. If a
term-preserving cover with uniform trinomial defining polynomials has
distance 2, then its base has distance 2. In particular, for a base
d\textgreater=4, every such cover has d'\textgreater=4, regardless of
degree. Multiplying A or B by a nonzero scalar does not affect the
statement (corresponding coordinate rescalings preserve weights).

\subsubsection{Proof}\label{proof-2}

Every column of either opposing check matrix is constant up to a sign on
a support of size three; absorb that sign into the coefficient of a
potential logical. No weight-one cycle exists.

Suppose a weight-three cycle uses three distinct columns. Normalize the
signs of columns and coefficients to elements of \{1,-1\}. If the three
coefficients are equal, every occupied check coordinate must occur in
exactly three columns, so the three supports coincide. The cycle is a
sum of two weight-two cycles; if it is nontrivial then at least one of
these two cycles is nontrivial. If two coefficients have one sign and
the third the opposite, a zero-sum occupied check coordinate must occur
in one column of each sign (all three signs together sum to ±1). Thus
the opposite-sign support must contain the disjoint union of the two
same-sign supports, of size six, impossible. Therefore d cannot be
exactly three.

If a cover has a weight-two logical, its opposing columns must be
proportional, hence have identical supports after sign normalization. By
inversion and signed block interchange we may use the X sector. There
are two cases.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  The two columns lie in different blocks. Then the cover polynomials
  A',B' are monomial translates of each other. Their projections A,B are
  also monomial translates, with no cancellations because the projection
  is term preserving. In the base, the corresponding two columns give a
  weight-two cycle with a nonzero augmentation in each block. Every
  X-boundary (Ar,Br) has augmentation zero in both blocks since
  aug(A)=aug(B)=3=0 in F\_3. Hence this cycle is nontrivial.
\item
  The two columns lie in the same block. Suppose B' has a support
  invariant under a nonidentity group translation g (the other case
  interchanges A,B). Translation by g acts freely on the three-element
  support, so g has order three, and B'=b(1+g+g²)=b(1-g)² for a monomial
  b. Term-preserving projection implies that the image h of g has order
  three, not one; otherwise all three terms would project to the same
  base term. The base B has the same form b0(1-h)². Set u=1-h. Then
  (u,0) is an X cycle since B u=0. If it were a boundary, there would
  exist r with Ar=u and Br=0. On each orbit of the order-three subgroup,
  multiplication by 1-h is the cyclic difference operator. The kernel of
  its square equals its image (both are the augmentation-zero subspace
  of the three-coordinate orbit). Thus r=(1-h)t for some t. This gives
  (1-h)(At-1)=0, so At-1 is constant on each h-orbit and has total
  augmentation zero in F\_3. But aug(A)=0, so aug(At-1)=-1, a
  contradiction. This proves a base weight-two logical. The
  swapped-block proof is identical with the corresponding sign.
\end{enumerate}

Both cases give d\_base\textless=2; since no weight-one cycle exists,
d\_base=2. The exclusion d'≠1,3 proved above now implies
d'\textgreater=4 whenever d\textgreater=4. QED.

\subsubsection{Consequence}\label{consequence-1}

The search family with B equal to the norm of an order-three subgroup
necessarily has d=2, not a large distance. This explains the previous HP
strict-norm campaign's null results in the connected branch. In the
general strict uniform class the first possible cover distance below a
base d\textgreater=5 is 4. The statement does not cover all coefficient
patterns, and does not by itself resolve arbitrary degradation in this
strict class. In particular it is not a general lower bound scaling with
d.

\subsection{Appendix D. Reproducibility and
scope}\label{appendix-d.-reproducibility-and-scope}

\textbf{Generalized family.} Nine parameter cases over GF(2), GF(3),
GF(5) and GF(7). Both base and cover ranks, connectivity and explicit
nontrivial witnesses checked; corrupted witnesses rejected. The columns
below are witness weights, not independently computed distances.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
p
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
s
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Base length
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Base k
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Base witness weight
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Cover length
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Cover k
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Cover witness weight
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
2 & 2 & 16 & 2 & 2 & 32 & 4 & 2 \\
2 & 3 & 36 & 2 & 3 & 72 & 4 & 2 \\
3 & 2 & 24 & 2 & 5 & 72 & 6 & 3 \\
3 & 3 & 54 & 2 & 6 & 162 & 6 & 3 \\
3 & 6 & 216 & 2 & 12 & 648 & 6 & 3 \\
5 & 2 & 40 & 2 & 5 & 200 & 10 & 5 \\
5 & 5 & 250 & 2 & 11 & 1250 & 10 & 5 \\
7 & 2 & 56 & 2 & 5 & 392 & 14 & 7 \\
7 & 7 & 686 & 2 & 15 & 4802 & 14 & 7 \\
\end{longtable}
}

\textbf{Strict ternary family.} Five cases checked with the separately
implemented GF(3) checker. The weight-six witness is nontrivial in the
cover and trivial in the base. Corrupted witnesses are rejected. The
j≥3, a≥18 regime of the main theorem is represented by (343,18).

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}rrrrrrc@{}}
\toprule\noalign{}
m & a & Base n & Base k & Cover n & Cover k & Main theorem domain \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
7 & 2 & 42 & 2 & 126 & 4 & No \\
49 & 6 & 294 & 2 & 882 & 4 & No \\
343 & 18 & 2058 & 2 & 6174 & 4 & Yes \\
343 & 17 & 2058 & 2 & 6174 & 4 & No \\
343 & 16 & 2058 & 2 & 6174 & 6 & No \\
\end{longtable}
}

Run both scripts using Python 3, standard library only, with assertions
enabled:

\begin{verbatim}
python3 verify_independent.py > strict_replay.json
python3 verify_generalized.py > generalized_replay.json
\end{verbatim}

The original local exhaustive-search scripts described in the historical
research drafts were not recovered. No original distance-search replay
or formal proof-assistant certification is claimed. The two current
verifiers do not replace the analytic arguments. The finite tests were
executed on 16 December 2026.

\subsection{References and prior art}\label{references-and-prior-art}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  B. C. B. Symons, A. Rajput and D. E. Browne, \emph{Sequences of
  Bivariate Bicycle Codes from Covering Graphs}, arXiv:2511.13560v3,
  Section 4.4, Conjecture 2. \url{https://arxiv.org/abs/2511.13560}.
\item
  Chen-chy, \emph{BB double-cover distance counterexamples}, existing
  binary counterexamples and distortion bounds.
  \url{https://github.com/Chen-chy/bb-double-cover-distance-counterexamples}.
\item
  Dated public deposit of the strict family, version 0.2:
  \url{https://doi.org/10.5281/zenodo.25306487}.
\end{enumerate}

\subsection{Contributions and review
status}\label{contributions-and-review-status}

Research direction and review: Aleksandr Gaifi. The project lead
confirms completed human review of the mathematical work. Generative
tools assisted mathematical derivation, computational implementation and
manuscript preparation. Independent external peer review and historical
priority remain unestablished.

\end{document}